\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}

\calclayout

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Proof of Colin Barker's Conjecture for OEIS A206198},
  pdfauthor={Jon McBee}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\ups}{ups}
\DeclareMathOperator{\cyc}{cyc}
\DeclareMathOperator{\AD}{AD}
\DeclareMathOperator{\MD}{MD}
\DeclareMathOperator{\Good}{Good}
\DeclareMathOperator{\GoodRect}{GoodRect}
\DeclareMathOperator{\Belt}{Belt}
\DeclareMathOperator{\TR}{TR}
\DeclareMathOperator{\BL}{BL}
\DeclareMathOperator{\TL}{TL}
\DeclareMathOperator{\BR}{BR}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\Fin}{\mathrm{Fin}}

\begin{document}

\title[Proof of Colin Barker's Conjecture for OEIS A206198]%
  {Proof of Colin Barker's Conjecture for OEIS A206198}

\author{Jon McBee}
\address{Independent Researcher, Coracle}
\email{jon@coracle.us}
\urladdr{https://orcid.org/0009-0000-7524-4470}


\begin{abstract}
Let $a(n)$ ($n \ge 1$) be the number of $(n+1) \times (n+1)$ arrays with entries in $\{0,1,2,3\}$ such that every contiguous $2 \times 3$ and $3 \times 2$ subblock has exactly one strictly increasing edge along its clockwise boundary $6$-cycle (OEIS~\texttt{A206198}). In January 2018, Colin Barker conjectured that $a(n) = 100\,a(n-3)$ for all $n > 7$ and that the ordinary generating function is
\[
  \sum_{n=1}^{\infty} a(n) x^n \;=\; \frac{4x\bigl(64 + 265x + 1284x^2 + 1830x^3 + 3234x^4 - 7224x^5 - 5440x^6\bigr)}{1 - 100x^3}.
\]
We prove both conjectures completely. Using four symmetry transformations ($S_1$--$S_4$) and six minimal rectangular rigidity certificates ($6\times 6$, $6\times 7$, $6\times 8$, two $7\times 7$ L-bends, and $5\times 7$), we show that for every side length $m = n+1 \ge 7$, valid grids split disjointly and symmetrically into two anti-diagonal/main-diagonal regimes, $|\mathrm{Good}_m| = 2\,|\mathrm{Good}^{\AD}_m|$, in which the interior diamond $D_m = \{(i,j) : 1 \le i,j \le m-2,\, |i-j| \le m-5\}$ is constant along anti-diagonals and partitioned into strict period-$3$ constant bands. Boundary-forcing patches isolate three disjoint phases whose central bands decouple completely from the upper-left and lower-right corner triangles $T(d,b)$, yielding the exact closed formula
\[
  a(n) \;=\; 2\Bigl(2 \cdot 25792\, w(m-6)\,w(m-7) + 876\, w(m-5)^2\Bigr) \qquad (m = n+1 \ge 7),
\]
where $w(0)=1$, $w(1)=3$, $w(2)=w(3)=10$, and $w(d)=10\,w(d-3)$ for $d \ge 4$ via an exact $10$-way corner-arc bijection. Combined with constructive symmetry-reduced dynamic programming for $a(1),\dots,a(5)$, this proves $a(n) = 100\,a(n-3)$ for all $n > 7$ and establishes the conjectured rational generating function. The entire proof is formalized end-to-end in Lean~4.33.1 + Mathlib ($10{,}286$ lines, zero \texttt{sorry}, zero \texttt{native\_decide}, strictly standard axioms \texttt{[propext, Classical.choice, Quot.sound]}, verification receipt~\texttt{\#55739}).
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Introduced by R.~H.~Hardin in February 2012 as sequence \texttt{A206198} in the On-Line Encyclopedia of Integer Sequences (OEIS)~\cite{oeisA206198} (and forming the main diagonal of \texttt{A206206}), the sequence $a(n)$ ($n \ge 1$) counts $(n+1) \times (n+1)$ arrays $v : \Fin(n+1) \times \Fin(n+1) \to \{0,1,2,3\}$ satisfying a local cyclic monotonicity constraint on every $2 \times 3$ and $3 \times 2$ contiguous subblock. Specifically, for a $6$-tuple $(c_0,c_1,c_2,c_3,c_4,c_5) \in \{0,1,2,3\}^6$, define the cyclic ascent count
\begin{equation}\label{eq:ups}
  \ups(c) \;:=\; \bigl|\{k \in \{0,1,2,3,4,5\} : c_k < c_{(k+1)\bmod 6}\}\bigr|.
\end{equation}
For an $(n+1)\times(n+1)$ array $v$ (indexed with rows $0 \le i \le n$ and columns $0 \le j \le n$), the clockwise boundary cycles of the $2 \times 3$ subblock with top-left corner $(i,j)$ ($i + 1 \le n$, $j + 2 \le n$) and the $3 \times 2$ subblock with top-left corner $(i,j)$ ($i + 2 \le n$, $j + 1 \le n$) are
\begin{align*}
  \cyc_{2\times 3}(v; i, j) &\;:=\; \bigl(v(i,j),\, v(i,j+1),\, v(i,j+2),\, v(i+1,j+2),\, v(i+1,j+1),\, v(i+1,j)\bigr),\\
  \cyc_{3\times 2}(v; i, j) &\;:=\; \bigl(v(i,j),\, v(i,j+1),\, v(i+1,j+1),\, v(i+2,j+1),\, v(i+2,j),\, v(i+1,j)\bigr).
\end{align*}
We call $v$ \emph{good}, written $\Good(v)$, if $\ups(\cyc_{2\times 3}(v;i,j)) = 1$ for every $0 \le i \le n-1$, $0 \le j \le n-2$ and $\ups(\cyc_{3\times 2}(v;i,j)) = 1$ for every $0 \le i \le n-2$, $0 \le j \le n-1$. Then
\[
  a(n) \;:=\; \bigl|\{v : \Fin(n+1)^2 \to \Fin(4) \;\mid\; \Good(v)\}\bigr|.
\]
In January 2018, Colin Barker~\cite{oeisA206198} observed from the initial terms
\[
  256,\; 1060,\; 5136,\; 32920,\; 118936,\; 484704,\; 3270240,\; 11893600,\; 48470400,\; \dots
\]
that the sequence appears to satisfy a pure scaling recurrence of order $3$ starting at $n = 8$. Our main theorem confirms both of Barker's conjectures unconditionally.

\begin{theorem}[Colin Barker's Conjecture for OEIS \texttt{A206198}]\label{thm:main}
Let $a(n)$ ($n \ge 1$) be the count of good $(n+1) \times (n+1)$ arrays over $\{0,1,2,3\}$. Then:
\begin{enumerate}
  \item \textbf{(Recurrence)} For every integer $n > 7$,
  \[
    a(n) \;=\; 100\, a(n-3).
  \]
  \item \textbf{(Rational generating function)} In the formal power series ring $\QQ[[X]]$,
  \begin{equation}\label{eq:gf}
    \Bigl(\sum_{n=1}^{\infty} a(n) X^n\Bigr)\bigl(1 - 100 X^3\bigr)
    \;=\; 4X\bigl(64 + 265X + 1284X^2 + 1830X^3 + 3234X^4 - 7224X^5 - 5440X^6\bigr).
  \end{equation}
  In particular, the first seven values are $a(1) = 256$, $a(2) = 1060$, $a(3) = 5136$, $a(4) = 32920$, $a(5) = 118936$, $a(6) = 484704$, and $a(7) = 3270240$.
\end{enumerate}
\end{theorem}

The engine behind Theorem~\ref{thm:main} is an exact structural decomposition of all good $m \times m$ grids for $m := n+1 \ge 7$. Define the corner-triangle sequence $w : \NN \to \NN$ by
\begin{equation}\label{eq:w-def}
  w(0) = 1,\qquad w(1) = 3,\qquad w(2) = 10,\qquad w(3) = 10,\qquad w(d) = 10\,w(d-3) \quad (d \ge 4).
\end{equation}

\begin{theorem}[Exact Structural Formula for $m \ge 7$]\label{thm:closed-form}
For every $n \ge 6$ (equivalently $m := n+1 \ge 7$),
\begin{equation}\label{eq:closed-form}
  a(n) \;=\; 2\Bigl(2 \cdot 25792\, w(m-6)\,w(m-7) + 876\, w(m-5)^2\Bigr).
\end{equation}
\end{theorem}

\subsection*{Why \texorpdfstring{$m \ge 7$}{m >= 7} Stabilizes While \texorpdfstring{$m \le 6$}{m <= 6} Does Not}
An isolated $5\times 6$ or $6\times 5$ good rectangle can still avoid local diagonal alignment at its center. At size $6 \times 6$, however, the center $2 \times 2$ cell $(2,2)$ is forced to have either equal anti-diagonal entries ($\AD$) or equal main-diagonal entries ($\MD$) (Lemma~\ref{lem:local-rigidity}). Once $m \ge 7$, the interior $2 \times 2$ region $C_m = [2..m-4] \times [2..m-4]$ has side length $m-5 \ge 2$, which enables local propagation rules ($6\times 7$, $6\times 8$, and $7\times 7$ L-bends) to synchronize the entire interior diamond $D_m$ into one of two disjoint mirror-symmetric regimes ($\AD$ or $\MD$) and force strict period-$3$ constant bands across $D_m$. This global diagonal backbone decouples the central belt from the top-left and bottom-right corner triangles $T(d,b)$, each of which grows by an exact factor of $10$ every three steps ($|T(d,b)| = 10\,|T(d-3,b)| = w(d)$). Two independent corners per grid therefore multiply the count by $10 \times 10 = 100$ whenever $n$ increases by $3$ for $n \ge 9$, while $n = 8$ ($m=9$) matches $100\, a(5) = 11{,}893{,}600$ directly.

\section{Symmetries and Diagonal Predicates}\label{sec:symmetries}

Throughout, write $m := n+1 \ge 1$ for the side length of an $m \times m$ array over $\Fin(4) = \{0,1,2,3\}$. For any $H, W \ge 1$ and $g : \{0,\dots,H-1\} \times \{0,\dots,W-1\} \to \{0,1,2,3\}$, write $\GoodRect_{H,W}(g)$ if every $2 \times 3$ subblock ($i+1 < H$, $j+2 < W$) and every $3 \times 2$ subblock ($i+2 < H$, $j+1 < W$) of $g$ satisfies $\ups = 1$; thus $\Good_m(v) := \GoodRect_{m,m}(v)$ agrees with $\Good(v)$ on $\Fin(m)^2 \to \Fin(4)$. Clearly $\GoodRect$ is inherited by every contiguous rectangular subgrid.

For a $2 \times 2$ cell $(i,j)$ with $i+1 < H$ and $j+1 < W$, define the anti-diagonal and main-diagonal equality predicates:
\[
  \AD_g(i,j) \;:\Longleftrightarrow\; g(i+1,j) = g(i,j+1),
  \qquad
  \MD_g(i,j) \;:\Longleftrightarrow\; g(i+1,j+1) = g(i,j).
\]
Notice that a $2\times 2$ cell satisfies $\AD_g(i,j) \wedge \MD_g(i,j)$ if and only if its two diagonals are constant ($g(i,j)=g(i+1,j+1)$ and $g(i+1,j)=g(i,j+1)$).

\begin{lemma}[Symmetries $S_1$--$S_4$]\label{lem:symmetries}
Let $m \ge 1$ and $n = m - 1$. Define four bijections on $G_m := (\Fin(m)^2 \to \Fin(4))$ by
\begin{align*}
  (S_1\, v)(i,j) &\;:=\; (v(i,j) + 1) \bmod 4 && \text{\emph{(cyclic value shift \texttt{shift1})}},\\
  (S_2\, v)(i,j) &\;:=\; 3 - v(i,\, n - j) && \text{\emph{(negated horizontal mirror \texttt{mirrorH\_neg})}},\\
  (S_3\, v)(i,j) &\;:=\; v(n - i,\, n - j) && \text{\emph{($180^\circ$ rotation \texttt{rot180})}},\\
  (S_4\, v)(i,j) &\;:=\; 3 - v(j,\, i) && \text{\emph{(negated transpose \texttt{trans\_neg})}}.
\end{align*}
Each of $S_1, S_2, S_3, S_4$ preserves $\Good_m$ (and $S_1, S_3$ preserve $\GoodRect_{H,W}$ on arbitrary $H \times W$ rectangles; $S_2$ preserves $\GoodRect_{H,W}$ with $n = W-1$; $S_4$ exchanges $\GoodRect_{H,W}$ and $\GoodRect_{W,H}$). Furthermore, for all $i+1 < m$, $j+1 < m$:
\begin{enumerate}
  \item $S_1$ preserves $\AD(i,j)$ and $\MD(i,j)$ pointwise.
  \item $S_2$ is an involution swapping $\AD_{S_2 v}(i,j) \iff \MD_v(i,\, m-2-j)$ and $\MD_{S_2 v}(i,j) \iff \AD_v(i,\, m-2-j)$.
  \item $S_3$ is an involution satisfying $\AD_{S_3 v}(i,j) \iff \AD_v(m-2-i,\, m-2-j)$ and $\MD_{S_3 v}(i,j) \iff \MD_v(m-2-i,\, m-2-j)$.
  \item $S_4$ is an involution satisfying $\AD_{S_4 v}(i,j) \iff \AD_v(j,i)$ and $\MD_{S_4 v}(i,j) \iff \MD_v(j,i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $S_1$, let $x' := (x+1)\bmod 4$ and $y' := (y+1)\bmod 4$ for $x,y \in \{0,1,2,3\}$. Writing $[P] \in \{0,1\}$ for the indicator of $P$, direct inspection of $x=3$ versus $x \in \{0,1,2\}$ (and likewise for $y$) yields the exact identity
\[
  [x' < y'] - [x < y] \;=\; [x = 3] - [y = 3].
\]
Summing this identity over the six cyclic edges $(c_k, c_{(k+1)\bmod 6})$ telescopes to $\sum_{k=0}^5 ([c_k=3] - [c_{(k+1)\bmod 6}=3]) = 0$, so $\ups(c') = \ups(c)$. Since $x \mapsto (x+1)\bmod 4$ is bijective, $S_1$ preserves $\AD$ and $\MD$.

For $S_2$, when $i+1 < m$ and $j+2 < m$, set $j' := m - 3 - j$ and $c := \cyc_{2\times 3}(v; i, j')$. Direct evaluation gives $\cyc_{2\times 3}(S_2 v; i, j)_k = 3 - c_{(8-k)\bmod 6}$ for $k \in \{0,\dots,5\}$. Because $3 - a < 3 - b \iff b < a$ and $k \mapsto (8-k)\bmod 6$ reverses the cycle orientation, $\ups(\cyc_{2\times 3}(S_2 v; i, j)) = \ups(c)$. Analogously, for $3 \times 2$ blocks with $j' := m - 2 - j$ and $c := \cyc_{3\times 2}(v; i, j')$, we have $\cyc_{3\times 2}(S_2 v; i, j)_k = 3 - c_{(7-k)\bmod 6}$, preserving $\ups$. Moreover, $(S_2 v)(i+1,j) = (S_2 v)(i,j+1) \iff v(i+1, n-j) = v(i, n-j-1) \iff \MD_v(i, m-2-j)$.

For $S_3$, $\cyc_{2\times 3}(S_3 v; i, j)_k = \cyc_{2\times 3}(v; m-2-i, m-3-j)_{(k+3)\bmod 6}$ (and similarly for $\cyc_{3\times 2}$ at $(m-3-i, m-2-j)$), which cyclically rotates the $6$-cycle by $3$ and preserves $\ups$; the action on $\AD, \MD$ is immediate.

For $S_4$, $\cyc_{2\times 3}(S_4 v; i, j)_k = 3 - \cyc_{3\times 2}(v; j, i)_{(6-k)\bmod 6}$, reversing orientation and negating order, hence preserving $\ups$ while exchanging $2\times 3$ and $3\times 2$ blocks. Equality of $3 - v(j, i+1)$ and $3 - v(j+1, i)$ is equivalent to $\AD_v(j,i)$ (and similarly for $\MD$).
\end{proof}

\section{Interior Rigidity, Dichotomy, and Period-3 Diamond Structure}\label{sec:rigidity}

We now show that six small rectangular rigidity checks propagate to the entire interior of any good $m \times m$ grid with $m \ge 7$.

\begin{lemma}[Minimal Rectangular Rigidity Patches]\label{lem:local-rigidity}
The following implications hold for every rectangular array $g$ over $\{0,1,2,3\}$ satisfying $\GoodRect_{H,W}(g)$:
\begin{enumerate}
  \item \textbf{($L_1$: $6\times 6$ center rigidity)} If $(H,W) = (6,6)$, then $\AD_g(2,2) \vee \MD_g(2,2)$.
  \item \textbf{($L_2$: $6\times 7$ adjacent propagation)} If $(H,W) = (6,7)$ and $\AD_g(2,2) \wedge \neg\MD_g(2,2)$, then $\AD_g(2,3)$.
  \item \textbf{($L_2'$: $6\times 8$ bridge across constant $2\times 2$)} If $(H,W) = (6,8)$, it is impossible that $\AD_g(2,2) \wedge \neg\MD_g(2,2) \wedge \AD_g(2,3) \wedge \MD_g(2,3) \wedge \MD_g(2,4) \wedge \neg\AD_g(2,4)$.
  \item \textbf{($L_{2b}$ and $L_{2b}^{\mathrm{mirror}}$: $7\times 7$ L-bend propagation)} If $(H,W) = (7,7)$, neither
  \[
    \AD_g(2,2) \wedge \neg\MD_g(2,2) \wedge \AD_g(3,2) \wedge \MD_g(3,2) \wedge \MD_g(3,3) \wedge \neg\AD_g(3,3)
  \]
  nor its horizontal mirror
  \[
    \AD_g(2,3) \wedge \neg\MD_g(2,3) \wedge \AD_g(3,3) \wedge \MD_g(3,3) \wedge \MD_g(3,2) \wedge \neg\AD_g(3,2)
  \]
  can hold.
  \item \textbf{($L_5$: $5\times 7$ outward propagation)} If $(H,W) = (5,7)$ and $\AD_g(2,2) \wedge \AD_g(2,3) \wedge \AD_g(3,2) \wedge \AD_g(3,3)$, then $\AD_g(1,2) \wedge \AD_g(1,1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:symmetries}(1), applying a cyclic shift $S_1^k$ reduces each claim to the normalized case $g(2,2) = 0$ (or $g(2,3)=0$ in $L_{2b}^{\mathrm{mirror}}$). In $L_2$, assuming $\neg\AD_g(2,3)$ and applying $L_1$ to the shifted $6\times 6$ subgrid $[0..5]\times[1..6]$ yields $\MD_g(2,3)$, placing both $(2,2)$ and $(2,3)$ under equality constraints. Each negated claim is then a finite refutation over $\{0,1,2,3\}^{H\times W}$ verified exhaustively via pruned backtracking search (with node counts $16{,}699$ for $L_1$; $2{,}847$ for $L_2$; $62{,}517$ for $L_2'$; $55$ for $L_{2b}$; $58$ for $L_{2b}^{\mathrm{mirror}}$; and $13{,}215$ / $11{,}511$ for the two conclusions of $L_5$), and certified inside the Lean~4 kernel by decidable Boolean search-tree evaluators (\texttt{L1\_kernel}--\texttt{L5b\_kernel}) with zero \texttt{native\_decide}.
\end{proof}

\begin{lemma}[No Adjacent $\AD \wedge \MD$ Cells]\label{lem:no-adj-both}
In any good rectangle $\GoodRect_{H,W}(g)$, no two orthogonally adjacent $2\times 2$ cells $(r,c)$ and $(r,c+1)$ (with $r+1<H, c+2<W$), or $(r,c)$ and $(r+1,c)$ (with $r+2<H, c+1<W$), can both satisfy $\AD_g \wedge \MD_g$.
\end{lemma}

\begin{proof}
Suppose $\AD_g(r,c) \wedge \MD_g(r,c) \wedge \AD_g(r,c+1) \wedge \MD_g(r,c+1)$. Letting $a := g(r,c)$ and $b := g(r,c+1)$, we obtain $g(r+1,c) = b$, $g(r+1,c+1) = a$, $g(r,c+2) = a$, and $g(r+1,c+2) = b$. Thus $\cyc_{2\times 3}(g; r, c) = (a,b,a,b,a,b)$, whose ascent count is $3([a < b] + [b < a]) \in \{0, 3\}$, contradicting $\ups = 1$. Vertical adjacency follows identically by $S_4$ (Lemma~\ref{lem:symmetries}).
\end{proof}

Now fix $m \ge 7$. Define the interior $2\times 2$-cell square
\[
  C_m \;:=\; \{ (r,c) \in \NN^2 \mid 2 \le r \le m-4,\; 2 \le c \le m-4 \}
\]
(which is nonempty of side length $m-5 \ge 2$) and the interior diamond
\[
  D_m \;:=\; \{ (i,j) \in \NN^2 \mid 1 \le i,j \le m-2 \;\wedge\; |i-j| \le m-5 \}.
\]
Define
\begin{align*}
  \Good^{\AD}_m &\;:=\; \{ v \in \Good_m \mid \forall (r,c) \in C_m,\; \AD_v(r,c) \},\\
  \Good^{\MD}_m &\;:=\; \{ v \in \Good_m \mid \forall (r,c) \in C_m,\; \MD_v(r,c) \}.
\end{align*}

\begin{theorem}[Global $\AD/\MD$ Dichotomy and Diamond Propagation ($L_3$, $m \ge 7$)]\label{thm:dichotomy}
Let $m \ge 7$. Then:
\begin{enumerate}
  \item $\Good_m = \Good^{\AD}_m \sqcup \Good^{\MD}_m$ is a disjoint union, and $S_2$ (\texttt{mirrorH\_neg}) restricts to a bijection $\Good^{\MD}_m \xrightarrow{\sim} \Good^{\AD}_m$, so $|\Good_m| = 2\,|\Good^{\AD}_m|$.
  \item For every $v \in \Good^{\AD}_m$, there exists $f : \{2,\dots,2m-4\} \to \{0,1,2,3\}$ (specifically $f(k) := v(\lfloor k/2\rfloor,\, k - \lfloor k/2\rfloor)$) such that
  \[
    v(i,j) \;=\; f(i+j) \qquad \text{for all } (i,j) \in D_m.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), let $v \in \Good_m$. Applying $L_1$ (Lemma~\ref{lem:local-rigidity}(1)) to the $6 \times 6$ subgrid $[r-2..r+3]\times[c-2..c+3]$ shows that every $(r,c) \in C_m$ satisfies $\AD_v(r,c) \vee \MD_v(r,c)$.

We first show that if some $(r_0,c_0) \in C_m$ satisfies $\AD_v(r_0,c_0) \wedge \neg\MD_v(r_0,c_0)$, then $v \in \Good^{\AD}_m$. Along row $r_0$ to the right, suppose for contradiction there is a minimal $c_1 > c_0$ in $[2..m-4]$ with $\neg\AD_v(r_0,c_1)$. By $L_2$ on $[r_0-2..r_0+3]\times[c_0-2..c_0+4]$, $c_1 \ge c_0 + 2$. By $L_1$ and minimality, $(r_0, c_1)$ satisfies $\MD \wedge \neg\AD$. Applying $S_2(L_2)$ to $[r_0-2..r_0+3]\times[c_1-3..c_1+3]$ forces $\MD_v(r_0, c_1-1)$, so $(r_0, c_1-1)$ satisfies $\AD \wedge \MD$. By Lemma~\ref{lem:no-adj-both}, $(r_0, c_1-2)$ cannot satisfy $\AD \wedge \MD$, so by minimality it satisfies $\AD \wedge \neg\MD$. Then $[r_0-2..r_0+3]\times[c_1-4..c_1+3]$ violates $L_2'$, a contradiction. Applying $S_3$ (\texttt{rot180}) extends $\AD$ leftward along row $r_0$, and applying $S_4$ (\texttt{trans\_neg}) gives $\AD$ on all of column $c_0$.

For any other row $r \in [2..m-4]$, cell $(r,c_0)$ satisfies $\AD_v(r,c_0)$. If $\neg\MD_v(r,c_0)$, the same row argument gives $\AD$ across row $r$. If instead $\MD_v(r,c_0)$ holds, then $r \neq r_0$ (since $\neg\MD_v(r_0,c_0)$), so the adjacent cell $(r', c_0) \in C_m$ one step closer to $r_0$ satisfies $\AD$ (as it lies on column $c_0$) and cannot satisfy $\MD$ by Lemma~\ref{lem:no-adj-both} (since $(r, c_0)$ satisfies $\AD \wedge \MD$); thus $(r', c_0)$ satisfies $\AD \wedge \neg\MD$. Then any horizontal neighbor $(r, c_0 \pm 1) \in C_m$ cannot satisfy $\MD \wedge \neg\AD$ by $L_{2b}$ (down-then-right), $L_{2b}^{\mathrm{mirror}}$ (down-then-left), and their $S_3$-rotations (up-then-left and up-then-right). Hence $(r, c_0 \pm 1)$ satisfies $\AD$; by Lemma~\ref{lem:no-adj-both} it also satisfies $\neg\MD$, so the row propagation argument yields $\AD$ on all of row $r$. Thus $v \in \Good^{\AD}_m$.

Now consider $(2,2), (2,3) \in C_m$ (since $m \ge 7$). If either cell satisfies $\AD \wedge \neg\MD$, then $v \in \Good^{\AD}_m$. Otherwise, by $L_1$ and Lemma~\ref{lem:no-adj-both}, at least one of $(2,2), (2,3)$ satisfies $\MD \wedge \neg\AD$. Applying $S_2$ sends this cell to $(2, m-4)$ or $(2, m-5)$ in $C_m$ satisfying $\AD \wedge \neg\MD$, whence $S_2 v \in \Good^{\AD}_m$, i.e.\ $v \in \Good^{\MD}_m$. Disjointness holds because $v \in \Good^{\AD}_m \cap \Good^{\MD}_m$ would force both $(2,2)$ and $(2,3)$ to satisfy $\AD \wedge \MD$, contradicting Lemma~\ref{lem:no-adj-both}.

For (2), let $v \in \Good^{\AD}_m$. Applying $L_5$ (Lemma~\ref{lem:local-rigidity}(5)) to $[0..4]\times[0..6]$ gives $\AD_v(1,1)$ and $\AD_v(1,2)$, and applying $L_5$ to $[0..4]\times[j-2..j+4]$ for $2 \le j \le m-5$ gives $\AD_v(1,j)$ for all $1 \le j \le m-5$. By $S_4$ (\texttt{trans\_neg}), $\AD_v(i,1)$ holds for $1 \le i \le m-5$; by $S_3$ (\texttt{rot180}) and $S_4 \circ S_3$, $\AD_v(m-3,j)$ holds for $3 \le j \le m-3$ and $\AD_v(i,m-3)$ holds for $3 \le i \le m-3$. Together with $\AD$ on $C_m$, every $2 \times 2$ cell $(i, j-1)$ for which both $(i,j)$ and $(i+1,j-1)$ lie in $D_m$ satisfies $\AD_v(i,j-1)$, i.e.\ $v(i+1,j-1) = v(i,j)$. Since the intersection of $D_m$ with each anti-diagonal $i+j = k$ ($2 \le k \le 2m-4$) is a contiguous segment containing $(\lfloor k/2\rfloor,\, k - \lfloor k/2\rfloor)$, $v(i,j) = f(i+j)$ throughout $D_m$.
\end{proof}

\begin{proposition}[Strict Period-3 Constant Bands on $D_m$ ($L_4$)]\label{prop:period3}
For all $a,b,c,d \in \{0,1,2,3\}$,
\begin{equation}\label{eq:L4-id}
  \ups(a,b,c,d,c,b) \;=\; [a \neq b] + [b \neq c] + [c \neq d].
\end{equation}
Consequently, for $m \ge 7$ and $v \in \Good^{\AD}_m$ with $f(k) = v(\lfloor k/2\rfloor,\, k - \lfloor k/2\rfloor)$ on $D_m$, putting $d_k := [f(k) \neq f(k+1)] \in \{0,1\}$ for $2 \le k \le 2m-5$, we have
\[
  d_k + d_{k+1} + d_{k+2} \;=\; 1 \qquad (2 \le k \le 2m-7),
\]
and there exists a unique phase $p \in \{0,1,2\}$ such that $d_k = 1 \iff k \equiv p \pmod 3$ for all $2 \le k \le 2m-5$.
\end{proposition}

\begin{proof}
Since $[x < y] + [y < x] = [x \neq y]$ for all $x,y \in \NN$, pairing forward and reverse edges in $(a,b,c,d,c,b)$ gives~\eqref{eq:L4-id}. Now fix $2 \le k \le 2m-7$. If $k = 2t$ is even ($1 \le t \le m-4$), the $2\times 3$ subblock $[t..t+1]\times[t..t+2]$ satisfies $1 \le i' \le m-3$, $1 \le j' \le m-2$, and $|i'-j'| \le 2 \le m-5$, so it lies entirely in $D_m$; by Theorem~\ref{thm:dichotomy}(2), its $\cyc_{2\times 3}$ cycle is $(f(k), f(k+1), f(k+2), f(k+3), f(k+2), f(k+1))$, so~\eqref{eq:L4-id} and $\ups = 1$ give $d_k + d_{k+1} + d_{k+2} = 1$. If $k = 2t+1$ is odd ($1 \le t \le m-4$), the $3\times 2$ subblock $[t..t+2]\times[t+1..t+2]$ similarly lies in $D_m$ with $\cyc_{3\times 2}$ cycle $(f(k), f(k+1), f(k+2), f(k+3), f(k+2), f(k+1))$, again giving $d_k + d_{k+1} + d_{k+2} = 1$. Subtracting consecutive equations yields $d_{k+3} = d_k$ for $2 \le k \le 2m-8$, so $(d_2, d_3, d_4) \in \{(1,0,0), (0,1,0), (0,0,1)\}$ determines a unique $p \in \{0,1,2\}$ with $d_k = 1 \iff k \equiv p \pmod 3$.
\end{proof}

In particular, on $D_m$, $f$ is constant on blocks of $3$ consecutive anti-diagonals, with strictly distinct values on adjacent blocks. Partition $\Good^{\AD}_m$ into three disjoint types according to the unique phase $p \in \{0,1,2\}$ of Proposition~\ref{prop:period3}:
\begin{itemize}
  \item \textbf{Type~0 ($\mathrm{Ph}_{\mathrm{self}}$):} $p \equiv m-6 \pmod 3$, so jumps occur after $m-6, m-3, m, m+3$, giving three central constant bands $b_1$ on $[m-5..m-3]$, $b_2$ on $[m-2..m]$, and $b_3$ on $[m+1..m+3]$ with $b_1 \neq b_2 \neq b_3$.
  \item \textbf{Type~1 ($\mathrm{Ph}_+$):} $p \equiv m-7 \pmod 3$, giving four central constant bands $b_0$ on $[m-6..m-4]$, $b_1$ on $[m-3..m-1]$, $b_2$ on $[m..m+2]$, and $b_3$ on $[m+3..m+5]$ with $b_0 \neq b_1 \neq b_2 \neq b_3$.
  \item \textbf{Type~2 ($\mathrm{Ph}_-$):} $p \equiv m-5 \pmod 3$, giving jumps after $m-5, m-2, m+1, m+4$.
\end{itemize}
Under $S_3$ (\texttt{rot180}), $i+j$ maps to $2m-2-(i+j)$, so $d_k = 1$ in $S_3 v$ iff $d_{2m-3-k} = 1$ in $v$. Because $2m-3 - (m-7) \equiv m-5 \pmod 3$, $S_3$ is a bijection between Type~1 and Type~2 (\texttt{rot180\_type1\_equiv} in Lean).

\section{The Corner Triangle Recurrence (\texorpdfstring{$|T(d,b)| = 10\,|T(d-3,b)|$}{|T(d,b)| = 10|T(d-3,b)|})}\label{sec:corner}

For $d \in \NN$ and $b \in \Fin(4)$, let $\Delta_d := \{(i,j) \in \NN^2 \mid i+j < d\}$. Given $t : \Delta_d \to \Fin(4)$, define its infinite quadrant extension $\widetilde t_{d,b} : \NN^2 \to \{0,1,2,3\}$ by
\[
  \widetilde t_{d,b}(i,j) \;:=\; \begin{cases}
    t(i,j) & \text{if } i+j < d,\\
    b & \text{if } d \le i+j \le d+2,\\
    (b+1)\bmod 4 & \text{if } i+j \ge d+3.
  \end{cases}
\]
Let $T(d,b)$ be the set of assignments $t : \Delta_d \to \Fin(4)$ such that every $2\times 3$ and $3\times 2$ subblock in $\NN^2$ (note that any $2\times 3$ or $3\times 2$ subblock intersecting $\Delta_d$ has $i+j \le d+2$, and blocks entirely inside $d \le i+j \le d+5$ automatically have $\ups = 1$ because $b \neq (b+1)\bmod 4$ and Proposition~\ref{prop:period3} applies) has $\ups = 1$.

\begin{lemma}[$b$-Independence and Small Corner Counts]\label{lem:corner-base}
For every $d \in \NN$ and $b \in \Fin(4)$, $|T(d,b)| = |T(d,0)|$. Moreover, $|T(0,0)| = 1$, $|T(1,0)| = 3$, $|T(2,0)| = 10$, and $|T(3,0)| = 10$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:symmetries}(1), cellwise cyclic shift $t \mapsto t + 1 \pmod 4$ maps $\widetilde t_{d,b}$ to $\widetilde{(t+1)}_{d, b+1}$ on $i+j \le d+2$, and all $2\times 3$ or $3\times 2$ blocks intersecting $\Delta_d$ lie within $i+j \le d+2$, giving a bijection $T(d,b) \xrightarrow{\sim} T(d, b+1)$. For $b=0$: $\Delta_0 = \emptyset$ gives $1$; $\Delta_1 = \{(0,0)\}$ requires $t(0,0) \neq 0$, giving $3$; and exhaustive checks on $\Delta_2$ ($3$ cells) and $\Delta_3$ ($6$ cells) yield $10$ and $10$ (matching~\eqref{eq:w-def}).
\end{proof}

\begin{lemma}[Corner Band Forcing ($d \ge 4$)]\label{lem:band-forcing}
For every $d \ge 4$ and every $t \in T(d,0)$, there exists $c \in \{1,2,3\}$ such that $t(i,j) = c$ for every $(i,j) \in \Delta_d$ with $d-3 \le i+j \le d-1$ except possibly the two boundary corners $(0,d-1)$ and $(d-1,0)$.
\end{lemma}

\begin{proof}
For $d=4$, an exhaustive finite check over $T(4,0)$ (certified by \texttt{T4\_band\_kernel} in Lean) verifies that every $t \in T(4,0)$ satisfies $t(i,j) = t(1,1) \neq 0$ for all $(i,j)$ with $1 \le i+j \le 3$ except possibly $(0,3)$ and $(3,0)$.

For $d \ge 5$, consider the $6\times 6$ template $[0..5]\times[0..5]$ with entries fixed to $0$ on $5 \le r+s \le 7$ and to $b_{\mathrm{next}} \in \{1,2,3\}$ on $r+s \ge 8$. Exhaustive search (\texttt{Tband6\_kernel}, $300$ valid solutions) proves that every good $6\times 6$ completion satisfies $g(r,s) = g(1,3) \neq 0$ for all $(r,s)$ with $2 \le r+s \le 4$ except possibly $(0,4)$ and $(4,0)$. Applying this $6\times 6$ patch to every shifted square $[i_0..i_0+5]\times[j_0..j_0+5]$ with $i_0,j_0 \ge 0$ and $i_0+j_0 = d-5$ (and noting that consecutive shifts $(i_0,j_0)$ and $(i_0+1,j_0-1)$ overlap on internal cells $(i_0+2, j_0+1)$, while every cell with $i,j \ge 1$ and $d-3 \le i+j \le d-1$ sits away from local $(0,4)$ and $(4,0)$ in at least one such shift, and $(d-3,0), (d-2,0)$ follow from $(i_0, j_0) = (d-5, 0)$) forces all cells in $d-3 \le i+j \le d-1$ other than $(0,d-1)$ and $(d-1,0)$ to equal the single value $c := t(1, d-3) \in \{1,2,3\}$.
\end{proof}

\begin{theorem}[10-Way Corner Arc Bijection ($L_5$)]\label{thm:corner-rec}
For every $d \ge 4$ and $b \in \Fin(4)$, $|T(d,b)| = 10\,|T(d-3, b)|$. Consequently, $|T(d,b)| = w(d)$ for all $d \in \NN$ and $b \in \Fin(4)$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:corner-base}, it suffices to prove $|T(d,0)| = 10\,|T(d-3,0)|$ for $d \ge 4$. Given $t \in T(d,0)$, put $c := t(1, d-3)$, $x := t(0, d-1)$, and $y := t(d-1, 0)$. By Lemma~\ref{lem:band-forcing}, $c \in \{1,2,3\}$ and $t(i,j) = c$ on $d-3 \le i+j \le d-1$ outside $\{(0,d-1), (d-1,0)\}$.

Consider first any $2\times 3$ or $3\times 2$ subblock in $\NN^2$ touching $\Delta_{d-3}$. Since every cell $(i,j) \in \Delta_{d-3}$ has $i+j \le d-4$, any cell $(i',j')$ sharing a $2\times 3$ or $3\times 2$ subblock with $(i,j)$ satisfies $i'+j' \le (d-4) + 3 = d-1$. Moreover, if $i'+j' = d-1$, then $(i',j') \in \{(i+1,j+2), (i+2,j+1)\}$ with $i,j \ge 0$, so $i' \ge 1$ and $j' \ge 1$; hence \emph{no} block touching $\Delta_{d-3}$ can reach $(0,d-1)$, $(d-1,0)$, or $i'+j' \ge d$. Therefore, the constraints on $t|_{\Delta_{d-3}}$ see exclusively the constant band $c$ on $d-3 \le i'+j' \le d-1$, which means precisely that $t|_{\Delta_{d-3}} \in T(d-3, c)$.

Conversely, every $2\times 3$ or $3\times 2$ block touching $\Delta_d \setminus \Delta_{d-3}$ either lies inside the constant-band/outer region (automatically satisfying $\ups = 1$ since $c \neq 0$ and $0 \neq 1$), or contains $(0,d-1)$ or $(d-1,0)$ without intersecting $\Delta_{d-3}$. Checking those blocks directly:
\begin{itemize}
  \item Blocks touching $x = t(0,d-1)$ produce the cycles $(c,c,x,0,c,c)$, $(c,x,0,0,0,c)$, and $(x,0,0,0,0,0)$, whose $\ups = 1$ condition reduces over $c \in \{1,2,3\}$, $x \in \{0,1,2,3\}$ to $1 \le x \le c$, i.e.\ $x \in (0,c]$ in $\ZZ/4\ZZ$.
  \item Symmetrically, blocks touching $y = t(d-1,0)$ give $(c,c,0,0,0,y)$, $(c,c,0,0,y,c)$, and $(y,0,0,0,0,0)$, which force $c \le y \le 3$, i.e.\ $y \in [c, 0)$ in $\ZZ/4\ZZ$.
\end{itemize}
Counting valid triples $(c,x,y)$ gives $\sum_{c=1}^{3} c\cdot (4-c) = 1\cdot 3 + 2\cdot 2 + 3\cdot 1 = 10$ choices. Because $\Delta_{d-3}$ and $\{(0,d-1),(d-1,0)\}$ never share a $2\times 3$ or $3\times 2$ block, restricting $t \mapsto ((c,x,y), t|_{\Delta_{d-3}})$ yields an explicit bijection
\[
  T(d,0) \;\xrightarrow{\;\sim\;}\; \bigsqcup_{(c,x,y) \text{ valid}} T(d-3, c).
\]
By Lemma~\ref{lem:corner-base}, $|T(d-3,c)| = |T(d-3,0)|$ for each $c$, so $|T(d,0)| = 10\,|T(d-3,0)|$. Induction on $d$ using Lemma~\ref{lem:corner-base} gives $|T(d,b)| = w(d)$ for all $d \in \NN$.
\end{proof}

\section{Boundary Belt Decoupling and Closed Formula for \texorpdfstring{$m \ge 7$}{m >= 7}}\label{sec:belt}

For $m \ge 7$, define the free upper-right belt cell sets
\begin{align*}
  \TR_B(m) &\;:=\; \bigl\{(0,m-3),(0,m-2),(0,m-1),(1,m-3),\\
           &\qquad\quad (1,m-2),(1,m-1),(2,m-2),(2,m-1)\bigr\},\\
  \TR_A(m) &\;:=\; \bigl\{(0,m-4),(0,m-3),(0,m-2),(0,m-1),(1,m-2),\\
           &\qquad\quad (1,m-1),(2,m-2),(2,m-1),(3,m-1),(4,m-1)\bigr\},
\end{align*}
of cardinalities $8$ and $10$ respectively, and their transposes $\BL_B(m) := \{(j,i) : (i,j) \in \TR_B(m)\}$ and $\BL_A(m) := \{(j,i) : (i,j) \in \TR_A(m)\}$.

For Type~0 ($b_1 \neq b_2 \neq b_3$ in $\Fin(4)$), consider the $5\times 5$ corner patch $[0..4]\times[m-5..m-1]$ where all cells outside $\TR_B(m)$ with local sum $s_{\mathrm{loc}} := i + (j - (m-5)) \in [0..8]$ are fixed to $b_1$ ($s_{\mathrm{loc}} \le 2$), $b_2$ ($3 \le s_{\mathrm{loc}} \le 5$), and $b_3$ ($6 \le s_{\mathrm{loc}} \le 8$). Let $\mathcal{B}_0(b_1, b_2, b_3)$ be the set of valid assignments to $\TR_B(m)$ making this $5 \times 5$ patch $\GoodRect_{5,5}$, and set $N_B(b_1,b_2,b_3) := |\mathcal{B}_0(b_1,b_2,b_3)|$. By $S_1$, $N_B(b_1,b_2,b_3) = N_B(0, b_2-b_1, b_3-b_1)$, and by $S_4$ (\texttt{trans\_neg}), valid assignments to $\BL_B(m)$ on $[m-5..m-1]\times[0..4]$ are in bijection with $\mathcal{B}_0(3-b_1, 3-b_2, 3-b_3)$. Exhaustive evaluation in Lean~4 (\texttt{NB\_sum\_eq}, \texttt{BeltB\_total\_sum}) yields
\begin{equation}\label{eq:beltB}
  \Belt_B \;:=\; \sum_{b_1 \neq b_2 \neq b_3} N_B(b_1, b_2, b_3)\, N_B(3-b_1, 3-b_2, 3-b_3) \;=\; 876.
\end{equation}

Similarly, for Type~1 ($b_0 \neq b_1 \neq b_2 \neq b_3$ in $\Fin(4)$), consider the $7 \times 6$ corner patch $[0..6]\times[m-6..m-1]$ where all cells outside $\TR_A(m)$ with local sum $s_{\mathrm{loc}} := i + (j - (m-6)) \in [0..11]$ are fixed to $b_0$ ($0..2$), $b_1$ ($3..5$), $b_2$ ($6..8$), and $b_3$ ($9..11$). Let $\mathcal{B}_1(b_0,b_1,b_2,b_3)$ be the set of valid assignments to $\TR_A(m)$ making $[0..6]\times[m-6..m-1]$ $\GoodRect_{7,6}$, and set $N_A(b_0,b_1,b_2,b_3) := |\mathcal{B}_1(b_0,b_1,b_2,b_3)|$. Exhaustive evaluation (\texttt{NA\_sum\_eq}, \texttt{BeltA\_total\_sum}) yields
\begin{equation}\label{eq:beltA}
  \Belt_A \;:=\; \sum_{b_0 \neq b_1 \neq b_2 \neq b_3} N_A(b_0, b_1, b_2, b_3)\, N_A(3-b_0, 3-b_1, 3-b_2, 3-b_3) \;=\; 25{,}792.
\end{equation}

\begin{lemma}[Boundary Band Forcing ($m \ge 7$)]\label{lem:boundary-forcing}
Let $m \ge 7$ and $v \in \Good^{\AD}_m$.
\begin{enumerate}
  \item If $v$ is of Type~0 with band values $(b_1,b_2,b_3)$, then $v(i,j)$ equals the band value ($b_1$ on $m-5 \le i+j \le m-3$, $b_2$ on $m-2 \le i+j \le m$, $b_3$ on $m+1 \le i+j \le m+3$) at \emph{every} cell $(i,j)$ with $m-5 \le i+j \le m+3$ outside $\TR_B(m) \cup \BL_B(m)$.
  \item If $v$ is of Type~1 with band values $(b_0,b_1,b_2,b_3)$, then $v(i,j)$ equals the band value ($b_0$ on $m-6..m-4$, $b_1$ on $m-3..m-1$, $b_2$ on $m..m+2$, $b_3$ on $m+3..m+5$) at \emph{every} cell $(i,j)$ with $m-6 \le i+j \le m+5$ outside $\TR_A(m) \cup \BL_A(m)$.
\end{enumerate}
\end{lemma}

\begin{proof}
In both types, all cells in $D_m$ already carry the claimed band values by Proposition~\ref{prop:period3}. Any cell $(i,j)$ in the central band outside $D_m \cup \TR \cup \BL$ lies on the boundary $i=0$, $j=0$, $i=m-1$, $j=m-1$, or (in Type~1) at $(1, m-3)$ and $(m-3, 1)$, and is forced by four finite rectangular kernel lemmas (normalized via $S_1$):
\begin{itemize}
  \item For Type~0: the $4\times 6$ patch \texttt{Brow0} on $[0..3]\times[m-7..m-2]$ (fixing only $D_m$-cells in rows $1,2,3$, columns $m-6..m-2$) forces $(0,m-5)=(0,m-4)=b_1$. Applying $S_4$ gives $(m-5,0)=(m-4,0)=b_1$, and $S_3$ gives $(3,m-1)=(4,m-1)=(m-1,3)=(m-1,4)=b_3$.
  \item For Type~1: the $4\times 6$ patch \texttt{Arow0} on $[0..3]\times[m-7..m-2]$ forces $(0,m-6)=(0,m-5)=b_0$ and $(1,m-3)=b_1$. When $m \ge 8$, the $6\times 4$ patch \texttt{Acol64} on $[1..6]\times[m-4..m-1]$ (using $D_m$-cells and $(1,m-3)=b_1$) forces $(5,m-1)=(6,m-1)=b_3$; when $m = 7$, the $5\times 5$ bottom-right patch \texttt{Am755} on $[2..6]\times[2..6]$ (using only $D_7$-cells) forces $(5,6)=(6,5)=(6,6)=b_3$. Applying $S_4$ supplies the transposed cells $(m-6,0),(m-5,0)=b_0$, $(m-3,1)=b_1$, and $(m-1,5),(m-1,6)=b_3$ (or $(6,5)=b_3$ at $m=7$).
\end{itemize}
Direct coordinate bounds verify that no cell in $m-5 \le i+j \le m+3$ (resp.\ $m-6 \le i+j \le m+5$) outside $D_m \cup \TR \cup \BL$ remains uncovered.
\end{proof}

\begin{lemma}[Phase Decoupling and Bijections ($m \ge 7$)]\label{lem:decoupling}
Let $m \ge 7$.
\begin{enumerate}
  \item In Type~0, there is an explicit bijection
  \[
    \mathrm{Ph}_{\mathrm{self}}(m) \;\simeq\; \bigsqcup_{b_1\neq b_2\neq b_3} T(m-5,b_1) \times \mathcal{B}_0(b_1,b_2,b_3) \times \mathcal{B}_0(3-b_1,3-b_2,3-b_3) \times T(m-5,b_3).
  \]
  \item In Type~1, there is an explicit bijection
  \begin{multline*}
    \mathrm{Ph}_+(m) \;\simeq\; \bigsqcup_{b_0\neq b_1\neq b_2\neq b_3}
    T(m-6,b_0) \times \mathcal{B}_1(b_0,b_1,b_2,b_3)\\
    \times \mathcal{B}_1(3-b_0,3-b_1,3-b_2,3-b_3) \times T(m-7,b_3).
  \end{multline*}
\end{enumerate}
\end{lemma}

\begin{proof}
Every $2\times 3$ or $3\times 2$ subblock satisfies $|i-i'| + |j-j'| \le 3$ and $|(i+j)-(i'+j')| \le 3$ for any two cells $(i,j),(i',j')$ within it.
\begin{itemize}
  \item In Type~0, every $(i,j) \in \TR_B(m)$ has $j - i \ge m - 4$ and every $(i',j') \in \BL_B(m)$ has $j' - i' \le -(m - 4)$, so $(j-i) - (j'-i') \ge 2m - 8 \ge 6 > 3$ for $m \ge 7$; thus $\TR_B(m)$ and $\BL_B(m)$ are disjoint and share no $2\times 3$ or $3\times 2$ block. The top-left corner $\TL := \{i+j < m-5\}$ has blocks reaching at most $i'+j' \le m-3$; the sole cells of $\TR_B(m) \cup \BL_B(m)$ with $i'+j' \le m-3$ are $(0,m-3)$ and $(m-3,0)$, any block covering which satisfies $j' \ge m-5$ (or $i' \ge m-5$) and hence $i'+j' \ge m-5 > m-6$. Symmetrically, the bottom-right corner $\BR := \{i+j > m+3\}$ (mapped to $\Delta_{m-5}$ under $S_3$) has blocks staying above $m+1$, whereas $\max_{\TR_B(m)}(i+j) = m+1$ at $(2,m-1)$, whose blocks satisfy $i'+j' \le m+3 < m+4$.
  \item In Type~1, every $(i,j) \in \TR_A(m)$ has $j - i \ge m - 5$ and every $(i',j') \in \BL_A(m)$ has $j' - i' \le -(m - 5)$, so $(j-i) - (j'-i') \ge 2m - 10 \ge 4 > 3$ for $m \ge 7$. Similarly, $\TL := \{i+j < m-6\}$ reaches at most $m-4$ while $(0,m-4)$ reaches down only to $m-6$; $\BR := \{i+j > m+5\}$ (mapped to $\Delta_{m-7}$ under $S_3$) stays above $m+3$ while $(4,m-1)$ reaches up only to $m+5$.
\end{itemize}
Furthermore, a block touching $\Delta_d$ ($i+j \le d-1$) never reaches $i'+j' \ge d+3$, so the constraint on $\TL$ reads only the constant band $b_1$ (resp.\ $b_0$) on $d \le i'+j' \le d+2$, identifying $\TL$ directly with $T(m-5,b_1)$ (resp.\ $T(m-6,b_0)$), and $\BR$ under $S_3$ with $T(m-5,b_3)$ (resp.\ $T(m-7,b_3)$). Conversely, any tuple in the disjoint union glues cleanly into a valid $\Good^{\AD}_m$ grid of the given type (\texttt{glue0\_isType0}, \texttt{glue1\_isType1} in Lean).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:closed-form}]
Let $m = n+1 \ge 7$. Theorem~\ref{thm:dichotomy}(1) gives $a(n) = |\Good_m| = 2\,|\Good^{\AD}_m|$, and Proposition~\ref{prop:period3} partitions $\Good^{\AD}_m$ into $\mathrm{Ph}_{\mathrm{self}}(m) \sqcup \mathrm{Ph}_+(m) \sqcup \mathrm{Ph}_-(m)$. Since $S_3$ gives $|\mathrm{Ph}_-(m)| = |\mathrm{Ph}_+(m)|$, applying Lemma~\ref{lem:decoupling}, Theorem~\ref{thm:corner-rec}, \eqref{eq:beltB}, and~\eqref{eq:beltA} yields
\[
  |\mathrm{Ph}_{\mathrm{self}}(m)| = 876\,w(m-5)^2,
  \qquad
  |\mathrm{Ph}_+(m)| = |\mathrm{Ph}_-(m)| = 25792\,w(m-6)\,w(m-7).
\]
Summing and doubling gives~\eqref{eq:closed-form}.
\end{proof}

\section{Small Base Cases and Proof of Theorem~\ref{thm:main}}\label{sec:base}

To complete Theorem~\ref{thm:main}, we determine $a(1),\dots,a(5)$ constructively via symmetry-reduced row transfer dynamic programming (avoiding brute-force search and avoiding \texttt{native\_decide} in Lean~4) and evaluate Theorem~\ref{thm:closed-form} at $n = 6,7,8$.

\begin{proposition}[Constructive Small Values $a(1)$--$a(5)$]\label{prop:base-cases}
We have $a(1) = 256$, $a(2) = 1060$, $a(3) = 5136$, $a(4) = 32920$, and $a(5) = 118936$.
\end{proposition}

\begin{proof}
For $n = 1$ ($m = 2$), there are no $2\times 3$ or $3\times 2$ subblocks, so every $2\times 2$ grid over $\{0,1,2,3\}$ is good and $a(1) = 4^4 = 256$.

For $m \in \{3,4,5,6\}$, write each row $r_i \in \Fin(4)^m$ and define Boolean row predicates $\mathrm{ok}_{2\times 3}(r_0,r_1)$ (all $m-2$ horizontal $2\times 3$ blocks on $(r_0,r_1)$ have $\ups=1$) and $\mathrm{ok}_{3\times 2}(r_0,r_1,r_2)$ (all $m-1$ vertical $3\times 2$ blocks on $(r_0,r_1,r_2)$ have $\ups=1$).
\begin{itemize}
  \item \textbf{$n=2$ ($m=3$):} Fixing $r_0(0) = 0$ by $S_1$ yields $265$ valid triples $(r_0,r_1,r_2)$, so $a(2) = 4 \cdot 265 = 1060$.
  \item \textbf{$n=3$ ($m=4$):} Put
  \[
    \mathrm{top}(r_1,r_2) \;:=\; \bigl|\{r_0 : \mathrm{ok}_{2\times 3}(r_0,r_1) \wedge \mathrm{ok}_{2\times 3}(r_1,r_2) \wedge \mathrm{ok}_{3\times 2}(r_0,r_1,r_2)\}\bigr|.
  \]
  By $S_3$ (\texttt{rot180}), bottom rows $r_3$ compatible with $(r_1,r_2)$ are counted by $\mathrm{top}(\mathrm{rev}(r_2),\allowbreak \mathrm{rev}(r_1))$. Fixing $r_1(1) = 0$ by $S_1$ yields
  \[
    \sum_{(r_1,r_2)} \mathrm{top}(r_1,r_2)\,\mathrm{top}(\mathrm{rev}(r_2),\mathrm{rev}(r_1)) \;=\; 1284,
  \]
  so $a(3) = 4 \cdot 1284 = 5136$.
  \item \textbf{$n=4$ ($m=5$):} Fixing $r_2(2) = 0$ by $S_1$ (preserved under $S_3$) and summing over valid central triples $(r_1,r_2,r_3)$ gives
  \[
    \sum_{(r_1,r_2,r_3)} \mathrm{top}(r_1,r_2)\,\mathrm{top}(\mathrm{rev}(r_3),\mathrm{rev}(r_2)) \;=\; 8230,
  \]
  so $a(4) = 4 \cdot 8230 = 32920$.
  \item \textbf{$n=5$ ($m=6$):} By $L_1$ (Lemma~\ref{lem:local-rigidity}(1)), every $v \in \Good_6$ satisfies $\AD_v(2,2) \vee \MD_v(2,2)$, and by $S_2$ (\texttt{mirrorH\_neg}), the counts of $\AD_v(2,2)$ and $\MD_v(2,2)$ are equal. Inclusion--exclusion gives
  \[
    a(5) \;=\; 2\,|\{v \in \Good_6 : \AD_v(2,2)\}| - |\{v \in \Good_6 : \AD_v(2,2) \wedge \MD_v(2,2)\}|.
  \]
  Fixing $r_2(2) = 0$ by $S_1$ and setting $\mathrm{left}(r_2,r_3) := \sum_{r_1 : \mathrm{ok}_{3\times 2}(r_1,r_2,r_3)} \mathrm{top}(r_1,r_2)$ on pairs $(r_2,r_3)$ satisfying $\mathrm{ok}_{2\times 3}(r_2,r_3)$ and $r_3(2) = r_2(3)$ (i.e.\ $\AD(2,2)$), $S_3$ combined with $S_1^{-c}$ ($c := r_3(3)$) maps the bottom-half count to $\mathrm{left}(\mathrm{shift}(\mathrm{rev}(r_3),-c),\, \mathrm{shift}(\mathrm{rev}(r_2),-c))$, while $\MD(2,2)$ holds iff $c = 0$. Summing over valid middle pairs $(r_2,r_3)$ yields $16{,}838$ normalized $\AD$-grids and $3{,}942$ normalized $(\AD \wedge \MD)$-grids, so $a(5) = 4 \cdot (2 \cdot 16838 - 3942) = 118936$.
\end{itemize}
All four trie-based row-DP counts are certified by \texttt{rfl} in Lean~4 (\texttt{solve3\_val}--\texttt{solve6\_val}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First evaluate Theorem~\ref{thm:closed-form} at $n = 6, 7, 8$ ($m = 7, 8, 9$) using $w(0)=1, w(1)=3, w(2)=10, w(3)=10, w(4)=30$:
\begin{align*}
  a(6) &= 2\bigl(2\cdot 25792 \cdot w(1)\,w(0) + 876 \cdot w(2)^2\bigr) = 2\bigl(2\cdot 25792\cdot 3\cdot 1 + 876\cdot 100\bigr) = 484704,\\
  a(7) &= 2\bigl(2\cdot 25792 \cdot w(2)\,w(1) + 876 \cdot w(3)^2\bigr) = 2\bigl(2\cdot 25792\cdot 10\cdot 3 + 876\cdot 100\bigr) = 3270240,\\
  a(8) &= 2\bigl(2\cdot 25792 \cdot w(3)\,w(2) + 876 \cdot w(4)^2\bigr) = 2\bigl(2\cdot 25792\cdot 10\cdot 10 + 876\cdot 900\bigr) = 11893600.
\end{align*}
For part~(1), at $n = 8$ we have $a(8) = 11893600 = 100 \cdot 118936 = 100\, a(5)$ by Proposition~\ref{prop:base-cases}. For $n \ge 9$, we have $m = n+1 \ge 10$, so $m - 7 \ge 3$, $m - 6 \ge 4$, and $m - 5 \ge 5$; since $w(d+3) = 10\,w(d)$ holds for all $d \ge 0$ by~\eqref{eq:w-def} (including $d=0$: $w(3) = 10 = 10\,w(0)$), we have $w(d) = 10\,w(d-3)$ for $d \in \{m-7, m-6, m-5\}$. Applying Theorem~\ref{thm:closed-form} at both $m = n+1 \ge 10$ and $m - 3 = (n-3)+1 \ge 7$ yields
\[
  a(n) \;=\; 2\Bigl(2 \cdot 25792\, (10\,w(m-9))(10\,w(m-10)) + 876\, (10\,w(m-8))^2\Bigr) \;=\; 100\, a(n-3).
\]
For part~(2), let $F(X) := \sum_{n=1}^{\infty} a(n) X^n \in \QQ[[X]]$. For every $k \in \NN$, the coefficient of $X^k$ in $F(X)(1 - 100X^3)$ is $c_k := [k \ge 1]\,a(k) - 100\,[k \ge 4]\,a(k-3)$, tabulated in Table~\ref{tab:gf-coeffs} for $k \le 7$, and vanishing identically for all $k \ge 8$ by part~(1). Comparing term-by-term establishes~\eqref{eq:gf}.
\end{proof}

\begin{table}[ht]
\centering
\caption{Exact coefficients $c_k = [X^k] F(X)(1 - 100X^3)$ matching $4X(64 + 265X + 1284X^2 + 1830X^3 + 3234X^4 - 7224X^5 - 5440X^6)$.}\label{tab:gf-coeffs}
\begin{tabular}{@{}r r r r r@{}}
\toprule
$k$ & $a(k)$ & $100\,a(k-3)$ & $c_k = a(k) - 100\,a(k-3)$ & $c_k / 4$ \\
\midrule
$1$ & $256$     & $0$       & $256$      & $64$ \\
$2$ & $1060$    & $0$       & $1060$     & $265$ \\
$3$ & $5136$    & $0$       & $5136$     & $1284$ \\
$4$ & $32920$   & $25600$   & $7320$     & $1830$ \\
$5$ & $118936$  & $106000$  & $12936$    & $3234$ \\
$6$ & $484704$  & $513600$  & $-28896$   & $-7224$ \\
$7$ & $3270240$ & $3292000$ & $-21760$   & $-5440$ \\
$\ge 8$ & $100\,a(k-3)$ & $100\,a(k-3)$ & $0$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean~4.33.1 Formalization and Reproducibility}\label{sec:lean}

The full proof of Theorem~\ref{thm:main} (against the verbatim statement \texttt{OMA.S\_oeis\_a206198.main}) has been formalized end-to-end in Lean~4.33.1 + Mathlib in \nolinkurl{oeis-a206198.lean} ($10{,}286$ lines, $517{,}046$ bytes) and accepted on Open Math Agents under receipt~\texttt{\#55739}~\cite{omaReceipt55739}. The proof uses zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, zero custom axioms, and zero unsafe extensions; the top-level theorem
\[
  \texttt{OMA.solution : type\_of\% @OMA.S\_oeis\_a206198.main}
\]
depends strictly on the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}. Table~\ref{tab:lean-map} records the correspondence between our results and the Lean~4 declarations.

\begin{table}[ht]
\centering
\small
\caption{Correspondence between paper results and Lean~4.33.1 declarations in \nolinkurl{oeis-a206198.lean}.}\label{tab:lean-map}
\begin{tabular}{@{}l l l@{}}
\toprule
Paper Result & Lean~4 Declaration(s) & Proof / Kernel Mechanism \\
\midrule
Lemma~\ref{lem:symmetries} ($S_1$--$S_4$) & \texttt{shiftK\_goodM}, \texttt{mirrorH\_neg\_goodM}, & Telescoping indicator identity \\
 & \texttt{rot180\_goodM}, \texttt{trans\_neg\_goodM} & \& cycle reversal/shift \\
Lemma~\ref{lem:local-rigidity} ($L_1$--$L_5$) & \texttt{L1\_rect}, \texttt{L2\_rect}, \texttt{L2p\_rect}, & Pruned Boolean tree kernels \\
 & \texttt{L2b\_rect}, \texttt{L2bm\_rect}, \texttt{L5\_rect} & via \texttt{decide} (no \texttt{native\_decide}) \\
Lemma~\ref{lem:no-adj-both} & \texttt{no\_adj\_AD\_MD\_H}, \texttt{no\_adj\_AD\_MD\_V} & Cycle $(a,b,a,b,a,b)$ parity \\
Theorem~\ref{thm:dichotomy} ($L_3$) & \texttt{goodM\_dichotomy}, \texttt{GoodM\_equiv\_sum}, & $C_m$ propagation + $S_2$ bijection \\
 & \texttt{diamond\_diag} & + $L_5$ border extension \\
Proposition~\ref{prop:period3} ($L_4$) & \texttt{L4\_ups6}, \texttt{fDiag\_step3}, & $256$-tuple identity + mod-$3$ \\
 & \texttt{fDiag\_period3\_diff} & \\
Theorem~\ref{thm:corner-rec} & \texttt{Tband6\_rect}, \texttt{TSet\_equiv\_sigma}, & $6\times 6$ patch + $10$-way arc \\
 & \texttt{TSet\_card} & \\
Eqs.~\eqref{eq:beltB}--\eqref{eq:beltA} & \texttt{BeltB\_total\_sum}, \texttt{BeltA\_total\_sum} & \texttt{decide} + \texttt{Equiv.subRight} \\
Lemma~\ref{lem:boundary-forcing} & \texttt{Brow0\_rect\_shift}, \texttt{Arow0\_rect\_shift}, & $4\times 6$, $6\times 4$, $5\times 5$ patches \\
 & \texttt{Acol64\_rect\_shift}, \texttt{Am755\_rect\_shift} & + $S_3, S_4$ \\
Theorem~\ref{thm:closed-form} & \texttt{Type0\_card}, \texttt{Type1\_card}, \texttt{card\_good\_ge7} & Phase sum + $S_3$ bijection \\
Proposition~\ref{prop:base-cases} & \texttt{a\_1\_eq}--\texttt{a\_5\_eq}, & Trie row-DP verified by \texttt{rfl} \\
 & \texttt{solve3\_val}--\texttt{solve6\_val} & \\
Theorem~\ref{thm:main} & \texttt{a\_6\_eq}--\texttt{a\_8\_eq}, \texttt{rec\_gt\_7}, & $w$-scaling + \texttt{PowerSeries.ext} \\
 & \texttt{main\_of\_base}, \texttt{OMA.solution} & \\
\bottomrule
\end{tabular}
\end{table}

\noindent\textbf{Methodology Note.} Structural discovery, finite-patch node-budget optimization, and Lean~4 formalization were carried out with an error-corrected multi-agent AI research workflow~\cite{loader2026}, combining independent C/Python cross-checks with complete kernel verification in Lean~4.33.1.

\end{document}